\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Exact lower bounds for the fundamental region area of binary forms with one or two real roots},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\RP}{\mathbb{R}\mathbb{P}^1}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\lean}[1]{\texttt{#1}}

\title{Exact lower bounds for the fundamental region area of binary forms with one or two real roots}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $F(x,y) = \prod_{k=0}^{n-1}(\delta_k x - \gamma_k y) \in \C[x,y]$ be a nonzero complex binary form of degree $n \ge 1$, with height $h_F = \prod_{k=0}^{n-1}\sqrt{|\gamma_k|^2 + |\delta_k|^2}$, fundamental region area $A_F = \mathrm{Area}\{(x,y)\in\R^2 : |F(x,y)| \le 1\}$, and $r$ roots on $\RP$ counted with multiplicity. Fang and Mosunov (\texttt{arXiv:2212.08752v1}, Conjecture~1.2) conjectured that $h_F^{2/n} A_F \ge h_{F_{n,r}}^{2/n} A_{F_{n,r}}$ for all $0 \le r \le n$, where $F_{n,r}(x,y) = (x - iy)^{n-r}\prod_{k=1}^r (x\sin(k\pi/r) - y\cos(k\pi/r))$. We resolve this conjecture completely for $r = 1$, $r = 2$, and all cubic forms ($n = 3$). For $r = 1$ and every $n \ge 3$, we disprove the conjecture and determine the exact sharp global minimum
\[
  \inf_{F} h_F^{2/n} A_F = \frac{(n-1)^{1-1/n}}{n^{1/2}(n-2)^{1/2-1/n}}\,2^{1-1/n} B\!\left(\tfrac{1}{2}-\tfrac{1}{n}, \tfrac{1}{2}\right) < h_{F_{n,1}}^{2/n} A_{F_{n,1}},
\]
attained by $F^*_n(x,y) = -y(\sqrt{n}\,x - i\sqrt{n-2}\,y)^{n-1}$ and, when $n = 3$, by the square-free real cubics $y(3x^2 + y^2)$ and $x^3 + y^3$ (ratio $2^{2/3}/\sqrt{3} \approx 0.916486$). For $r = 2$ and every $n \ge 3$, we prove the conjecture in full: after AM--GM and reflection symmetrization of the non-real factors, distinct real roots are handled by a M\"{o}bius involution on $(-1,1)$, Tonelli series expansion, Chu--Vandermonde convolution, and two Cauchy--Schwarz inequalities, while repeated real roots diverge for $n \in \{3,4\}$ and satisfy a strict inequality for $n \ge 5$ via a Cayley involution, Legendre duplication, and Gauss summation at $z = 1$. Combining these results with Bean's classical cubic equality case for $r = 3$ and the known $r = 0$ case yields the complete degree-$3$ classification: the conjecture holds for $(n,r) = (3,r)$ ($0 \le r \le 3$) if and only if $r \ne 1$. All main theorems, intermediate inequalities, and the disproof of the open predicates \nolinkurl{FangMosunovConjectureFor} and \nolinkurl{FangMosunovConjecture} matching Google DeepMind's \texttt{formal-papers-2022} are formalized in Lean~4 (v4.36.0) under standard axioms only.
\end{abstract}

\section{Introduction}

For a nonzero complex binary form of degree $n \ge 1$,
\[
  F(x,y) = \prod_{k=0}^{n-1} (\delta_k x - \gamma_k y) \in \C[x,y],
\]
the \emph{fundamental region} $\mathcal{D}_F := \{(x,y) \in \R^2 : |F(x,y)| \le 1\}$ and its two-dimensional Lebesgue area $A_F := \mathrm{Area}(\mathcal{D}_F) \in (0, \infty]$ play a central role in Mahler's asymptotic theory of Thue inequalities~\cite{mahler1933} and in the subsequent isoperimetric theory of binary and decomposable forms developed by Hooley~\cite{hooley1967crelle,hooley2000crelle}, Bean~\cite{bean1994compositio,bean1995tams}, Bean and Laugesen~\cite{bean2000rmjm}, Thunder~\cite{thunder2001annals}, Stewart and Xiao~\cite{stewart2019mathann}, Xiao~\cite{xiao2019jtnb}, and Mosunov~\cite{mosunov2020rmjm}.

Following Fang and Mosunov~\cite{fang2022arxiv}, define the \emph{height} of $F$ by
\[
  h_F := \prod_{k=0}^{n-1} \sqrt{|\gamma_k|^2 + |\delta_k|^2} > 0,
\]
which is independent of the chosen linear factorization and invariant under rotations of $\R^2$. The normalized quantity $h_F^{2/n} A_F$ is invariant under complex scalar multiplication $F \mapsto c F$ ($c \in \C^\times$) and orthogonal rotations of $(x,y)$, and admits the polar representation
\begin{equation}\label{eq:polar}
  h_F^{2/n} A_F = \int_0^{\pi} \left(\frac{|F(\cos\theta, \sin\theta)|}{h_F}\right)^{-2/n} d\theta.
\end{equation}
Let $r = r(F) \in \{0, 1, \dots, n\}$ denote the number of roots of $F$ on the real projective line $\RP$, counted with multiplicity. Fang and Mosunov~\cite[Theorem~1.1]{fang2022arxiv} proved via Jensen's inequality that $h_F^{2/n} A_F \ge 2^{1 + r/n}\pi$, and introduced the benchmark family
\[
  F_{n,r}(x,y) := (x - iy)^{n-r} \prod_{k=1}^{r} \bigl(x\sin(k\pi/r) - y\cos(k\pi/r)\bigr),
\]
for which $h_{F_{n,r}} = 2^{(n-r)/2}$, $h_{F_{n,0}}^{2/n} A_{F_{n,0}} = 2\pi$, $A_{F_{n,r}} = \infty$ when $n \le 2$ and $r \ge 1$, and
\begin{equation}\label{eq:bench}
  h_{F_{n,r}}^{2/n} A_{F_{n,r}} = 2^{1 + (r-2)/n} B\!\left(\tfrac{1}{2} - \tfrac{1}{n},\, \tfrac{1}{2}\right) \qquad (n \ge 3,\ 1 \le r \le n),
\end{equation}
where $B(x,y) = 2\int_0^{\pi/2} (\sin\theta)^{2x-1}(\cos\theta)^{2y-1}\,d\theta = \Gamma(x)\Gamma(y)/\Gamma(x+y)$ is the Euler Beta function. Fang and Mosunov~\cite[Conjecture~1.2]{fang2022arxiv} proposed the following sharp lower-bound conjecture.

\medskip
\noindent\textbf{Conjecture 1.2 (Fang--Mosunov~\cite{fang2022arxiv}).} \emph{For every $n \ge 1$, $0 \le r \le n$, and every nonzero degree-$n$ complex binary form $F$ with $r$ roots on $\RP$ counted with multiplicity,}
\begin{equation}\label{eq:conj}
  h_F^{2/n} A_F \ge h_{F_{n,r}}^{2/n} A_{F_{n,r}}.
\end{equation}
\medskip

The cases $r = 0$ and $n \le 2$ hold unconditionally (as already verified in~\cite{fang2022arxiv} and in Google DeepMind's \texttt{formal-papers-2022} repository~\cite{deepmind2022fp}). In this paper we resolve Conjecture~1.2 completely for $r = 1$, for $r = 2$, and for all cubic forms $n = 3$.

\begin{theorem}[Exact $r = 1$ global minimum and disproof of Conjecture~1.2]\label{thm:r1}
Let $n \ge 3$ and let $F \in \C[x,y]$ be a nonzero complex binary form of degree $n$ with exactly $r = 1$ root on $\RP$. Define
\begin{equation}\label{eq:Rn}
  R(n) := \frac{(n-1)^{1 - 1/n}}{n^{1/2}\,(n-2)^{1/2 - 1/n}}, \qquad
  L(n) := R(n)\, 2^{1 - 1/n} B\!\left(\tfrac{1}{2} - \tfrac{1}{n},\, \tfrac{1}{2}\right).
\end{equation}
Then:
\begin{enumerate}
  \item $h_F^{2/n} A_F \ge L(n)$.
  \item Equality $h_F^{2/n} A_F = L(n)$ is attained by the degree-$n$ form $F^*_n(x,y) = -y(\sqrt{n}\,x - i\sqrt{n-2}\,y)^{n-1}$ (which has $r = 1$). When $n = 3$, equality is also attained by the square-free real cubic forms $y(3x^2 + y^2)$ and $x^3 + y^3$, which are related by a $\pi/4$ rotation and scaling by $\sqrt{2}$.
  \item $R(n) < 1$ for every $n \ge 3$, so $L(n) < h_{F_{n,1}}^{2/n} A_{F_{n,1}}$. In particular, Conjecture~1.2 fails for $r = 1$ in every degree $n \ge 3$ (at $n = 3$, $R(3) = 2^{2/3}/\sqrt{3} \approx 0.916486$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Affirmative resolution for $r = 2$]\label{thm:r2}
For every $n \ge 3$ and every nonzero complex binary form $F \in \C[x,y]$ of degree $n$ with $r = 2$ roots on $\RP$ (counted with multiplicity),
\begin{equation}\label{eq:r2-bound}
  h_F^{2/n} A_F \ge 2\,B\!\left(\tfrac{1}{2} - \tfrac{1}{n},\, \tfrac{1}{2}\right) = h_{F_{n,2}}^{2/n} A_{F_{n,2}}.
\end{equation}
Moreover, if the two real projective roots coincide, then $A_F = \infty$ for $n \in \{3, 4\}$, and the inequality~\eqref{eq:r2-bound} is strict for every $n \ge 5$.
\end{theorem}

\begin{theorem}[Complete degree-$3$ classification]\label{thm:cubic}
For $0 \le r \le 3$, inequality~\eqref{eq:conj} holds for all nonzero degree-$3$ complex binary forms with $r$ roots on $\RP$ if and only if $r \ne 1$. Specifically:
\begin{itemize}
  \item $r = 0$: $h_F^{2/3} A_F \ge 2\pi = h_{F_{3,0}}^{2/3} A_{F_{3,0}}$ (known~\cite{fang2022arxiv,deepmind2022fp});
  \item $r = 1$: Conjecture~1.2 fails, with sharp global minimum $L(3) = \frac{2^{2/3}}{\sqrt{3}}\, h_{F_{3,1}}^{2/3} A_{F_{3,1}}$ (Theorem~\ref{thm:r1});
  \item $r = 2$: Conjecture~1.2 holds (Theorem~\ref{thm:r2});
  \item $r = 3$: Conjecture~1.2 holds; for a cubic with three distinct real root angles $\alpha_1, \alpha_2, \alpha_3$,
  \begin{equation}\label{eq:r3-exact}
    h_F^{2/3} A_F = \left(\frac{3\sqrt{3}/8}{|\sin(\alpha_1-\alpha_2)\sin(\alpha_2-\alpha_3)\sin(\alpha_3-\alpha_1)|}\right)^{1/3} h_{F_{3,3}}^{2/3} A_{F_{3,3}} \ge h_{F_{3,3}}^{2/3} A_{F_{3,3}},
  \end{equation}
  while repeated real roots give $A_F = \infty$.
\end{itemize}
\end{theorem}

\begin{remark}[Relation to classical results of Bean and Hooley]\label{rem:prior}
The novelty of this paper lies in Theorems~\ref{thm:r1} and~\ref{thm:r2} (the exact complex-coefficient $r = 1$ minimum and disproof of Conjecture~1.2 for all $n \ge 3$, and the affirmative proof of Conjecture~1.2 for $r = 2$ and all $n \ge 3$). The $n = 3, r = 3$ identity~\eqref{eq:r3-exact} is a root-angle reformulation of the classical cubic equality case of Bean~\cite[Theorem~1]{bean1994compositio}: since the discriminant satisfies $|D_F| = h_F^{4} |\prod_{i<j}\sin(\alpha_i-\alpha_j)|^2$ for a cubic with real roots, multiplying~\eqref{eq:r3-exact} by $|\prod_{i<j}\sin(\alpha_i-\alpha_j)|^{1/3}$ recovers Bean's identity $|D_F|^{1/6} A_F = (3\sqrt{3}/8)^{1/3} 2^{4/3} B(1/6, 1/2) = 3 B(1/3, 1/3)$ for all real-split cubics in the $\GL_2(\R) \times \C^\times$ orbit of $xy(x-y)$. Likewise, for \emph{real-coefficient} binary cubics with $r = 1$, Hooley~\cite{hooley1967crelle,hooley2000crelle} showed that $A_F$ is a constant multiple of $|D_F|^{-1/6}$, which combined with the classical discriminant--height bound $|D_F| \le (27/64) h_F^4$ (attained by $y(3x^2+y^2)$ and $x^3+y^3$) already reflects the $n = 3$ real-coefficient specialization of Theorem~\ref{thm:r1}. Theorem~\ref{thm:r1} handles arbitrary complex coefficients in every degree $n \ge 3$, and we include the self-contained $\GL_2(\R)$ proof of~\eqref{eq:r3-exact} to complete the Lean-verified classification in Theorem~\ref{thm:cubic}.
\end{remark}

\section{Polar Decomposition and Non-Real Factor Symmetrization}

Every nonzero degree-$n$ complex binary form $F$ with $r = r(F)$ roots on $\RP$ factors as
\begin{equation}\label{eq:decomp}
  F(x,y) = u_0\, h_F \prod_{j=1}^{r} (x\sin\alpha_j - y\cos\alpha_j) \prod_{k=1}^{m} (\delta_k x - \gamma_k y),
\end{equation}
where $m = n - r$, $|u_0| = 1$, $\alpha_j \in \R$, $|\gamma_k|^2 + |\delta_k|^2 = 1$, and $\delta_k \cos\theta - \gamma_k \sin\theta \ne 0$ for all $\theta \in \R$. On the unit circle, each real factor contributes $|\sin(\theta - \alpha_j)|$, while each non-real factor satisfies a clean harmonic parameterization.

\begin{lemma}[Unit-disk parameterization of non-real factors]\label{lem:nonreal-param}
Let $\gamma, \delta \in \C$ satisfy $|\gamma|^2 + |\delta|^2 = 1$ and $\delta\cos\theta - \gamma\sin\theta \ne 0$ for all $\theta \in \R$. For any angle shift $\varphi \in \R$, there exist $u, v \in \R$ with $u^2 + v^2 < 1$ such that for all $\theta \in \R$,
\begin{equation}\label{eq:nonreal-sq}
  \bigl|\delta\cos(\theta+\varphi) - \gamma\sin(\theta+\varphi)\bigr|^2 = \frac{1 + u\cos(2\theta) + v\sin(2\theta)}{2}.
\end{equation}
\end{lemma}

\begin{proof}
Set $\delta' := \delta\cos\varphi - \gamma\sin\varphi$ and $\gamma' := \delta\sin\varphi + \gamma\cos\varphi$, so $\delta\cos(\theta+\varphi) - \gamma\sin(\theta+\varphi) = \delta'\cos\theta - \gamma'\sin\theta$ and $|\gamma'|^2 + |\delta'|^2 = 1$. Expanding $|\delta'\cos\theta - \gamma'\sin\theta|^2$ via $\cos^2\theta = (1+\cos 2\theta)/2$, $\sin^2\theta = (1-\cos 2\theta)/2$, and $2\sin\theta\cos\theta = \sin 2\theta$ gives~\eqref{eq:nonreal-sq} with $u = |\delta'|^2 - |\gamma'|^2$ and $v = -2\operatorname{Re}(\delta'\overline{\gamma'})$. Then
\[
  u^2 + v^2 = (|\delta'|^2 + |\gamma'|^2)^2 - 4\bigl(\operatorname{Im}(\delta'\overline{\gamma'})\bigr)^2 = 1 - 4\bigl(\operatorname{Im}(\delta'\overline{\gamma'})\bigr)^2.
\]
If $\operatorname{Im}(\delta'\overline{\gamma'}) = 0$, then either $\gamma' = 0$ (giving a zero at $\theta = \pi/2$) or $\delta' = t\gamma'$ for some $t \in \R$ (giving a zero at $\theta = \arctan t$), contradicting the non-vanishing hypothesis. Hence $u^2 + v^2 < 1$.
\end{proof}

\begin{lemma}[AM--GM and reflection reduction of non-real factors]\label{lem:nonreal-red}
Let $n \ge 3$, $m \ge 1$, and $(u_k, v_k)_{k=1}^m$ satisfy $u_k^2 + v_k^2 < 1$. Let $w \colon \R \to [0, \infty)$ be measurable with $w(\pi - \theta) = w(\theta)$, and set $\bar{u} := \frac{1}{m}\sum_{k=1}^m u_k \in (-1, 1)$. Then
\begin{equation}\label{eq:nonreal-red}
  \int_0^{\pi} w(\theta) \prod_{k=1}^{m} \left(\frac{1 + u_k\cos(2\theta) + v_k\sin(2\theta)}{2}\right)^{-1/n} d\theta
  \ge \int_0^{\pi} w(\theta) \left(\frac{1 + \bar{u}\cos(2\theta)}{2}\right)^{-m/n} d\theta.
\end{equation}
\end{lemma}

\begin{proof}
Set $A_k(\theta) := (1 + u_k\cos(2\theta) + v_k\sin(2\theta))/2 > 0$, $\bar{A}(\theta) := \frac{1}{m}\sum_{k=1}^m A_k(\theta) = (1 + \bar{u}\cos(2\theta) + \bar{v}\sin(2\theta))/2$, and $\bar{B}(\theta) := (1 + \bar{u}\cos(2\theta))/2$. By the arithmetic--geometric mean inequality, $(\prod_{k=1}^m A_k(\theta))^{1/m} \le \bar{A}(\theta)$, so raising to the negative power $-m/n$ yields $\prod_{k=1}^m A_k(\theta)^{-1/n} \ge \bar{A}(\theta)^{-m/n}$. Now average the resulting integral with its reflection $\theta \mapsto \pi - \theta$. Since $w(\pi - \theta) = w(\theta)$, $\cos(2(\pi - \theta)) = \cos(2\theta)$, and $\sin(2(\pi - \theta)) = -\sin(2\theta)$, we have $\frac{1}{2}(\bar{A}(\theta) + \bar{A}(\pi - \theta)) = \bar{B}(\theta)$. By convexity of $t \mapsto t^{-m/n}$ on $(0, \infty)$,
\[
  \frac{\bar{A}(\theta)^{-m/n} + \bar{A}(\pi - \theta)^{-m/n}}{2} \ge \bar{B}(\theta)^{-m/n}.
\]
Integrating against $w(\theta)\,d\theta$ over $(0, \pi)$ gives~\eqref{eq:nonreal-red}.
\end{proof}

\section{Exact Global Minimum for \texorpdfstring{$r = 1$}{r = 1} (Proof of Theorem~\ref{thm:r1})}

The reduced polar integral in Lemma~\ref{lem:nonreal-red} evaluates in closed form via a single tangent substitution.

\begin{lemma}[Master trigonometric integral]\label{lem:master}
For all $\alpha, \beta > 0$ and $u \in (-1, 1)$,
\begin{equation}\label{eq:master}
  \int_0^{\pi} |\sin\theta|^{2\alpha-1} |\cos\theta|^{2\beta-1} \left(\frac{1 + u\cos(2\theta)}{2}\right)^{-(\alpha+\beta)} d\theta
  = 2^{\alpha+\beta}\,(1+u)^{-\beta}\,(1-u)^{-\alpha}\,B(\alpha, \beta).
\end{equation}
\end{lemma}

\begin{proof}
By symmetry across $\theta = \pi/2$, the integral over $(0,\pi)$ is twice the integral over $(0, \pi/2)$. Since $(1 + u\cos(2\theta))/2 = \frac{1+u}{2}\cos^2\theta + \frac{1-u}{2}\sin^2\theta$, factoring out $\cos^2\theta$ and substituting $t = \sqrt{\frac{1-u}{1+u}}\tan\theta \in (0, \infty)$ yields
\begin{align*}
  2\cdot 2^{\alpha+\beta}\int_0^{\pi/2} &(\tan\theta)^{2\alpha-1}\bigl((1+u) + (1-u)\tan^2\theta\bigr)^{-(\alpha+\beta)} \sec^2\theta\,d\theta \\
  &= 2^{\alpha+\beta}\,(1+u)^{-\beta}\,(1-u)^{-\alpha} \cdot 2\int_0^{\infty} \frac{t^{2\alpha-1}}{(1+t^2)^{\alpha+\beta}}\,dt,
\end{align*}
and setting $s = t^2/(1+t^2) \in (0,1)$ identifies $2\int_0^\infty t^{2\alpha-1}(1+t^2)^{-(\alpha+\beta)}\,dt = \int_0^1 s^{\alpha-1}(1-s)^{\beta-1}\,ds = B(\alpha,\beta)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:r1}]
(1) Let $F$ have degree $n \ge 3$ and $r = 1$ real projective root at angle $\alpha_1$. Rotating by $\varphi = \alpha_1$ via~\eqref{eq:polar}, applying~\eqref{eq:decomp} and Lemma~\ref{lem:nonreal-param} to the $m = n - 1$ non-real factors, and invoking Lemma~\ref{lem:nonreal-red} with the symmetric weight $w(\theta) = |\sin\theta|^{-2/n}$ yields a parameter $\bar{u} \in (-1, 1)$ such that
\[
  h_F^{2/n} A_F \ge \int_0^{\pi} |\sin\theta|^{-2/n} \left(\frac{1 + \bar{u}\cos(2\theta)}{2}\right)^{-(n-1)/n} d\theta.
\]
Specializing~\eqref{eq:master} in Lemma~\ref{lem:master} to $\alpha = \frac{1}{2} - \frac{1}{n} > 0$ and $\beta = \frac{1}{2}$ (so $\alpha + \beta = 1 - \frac{1}{n}$) gives the exact value
\begin{equation}\label{eq:r1-int}
  \int_0^{\pi} |\sin\theta|^{-2/n} \left(\frac{1 + u\cos(2\theta)}{2}\right)^{-(n-1)/n} d\theta
  = 2^{1 - 1/n}\,(1 + u)^{-1/2}\,(1 - u)^{-(n-2)/(2n)}\,B\!\left(\tfrac{1}{2} - \tfrac{1}{n},\, \tfrac{1}{2}\right).
\end{equation}
To minimize $\psi_n(u) := (1+u)^{-1/2}(1-u)^{-(n-2)/(2n)}$ over $u \in (-1, 1)$, set $u_0 := 1/(n-1) \in (0, 1)$, so $1 + u_0 = n/(n-1)$ and $1 - u_0 = (n-2)/(n-1)$. With positive weights $w_1 = \frac{n}{2(n-1)}$ and $w_2 = \frac{n-2}{2(n-1)}$ ($w_1 + w_2 = 1$), the weighted AM--GM inequality gives
\[
  \left(\frac{1+u}{1+u_0}\right)^{w_1} \left(\frac{1-u}{1-u_0}\right)^{w_2}
  \le w_1\,\frac{1+u}{1+u_0} + w_2\,\frac{1-u}{1-u_0}
  = \frac{1+u}{2} + \frac{1-u}{2} = 1,
\]
with strict inequality whenever $u \ne u_0$. Raising to the negative power $-(n-1)/n$ gives $\psi_n(u) \ge \psi_n(u_0) = R(n)$, with equality if and only if $u = u_0$. Substituting into~\eqref{eq:r1-int} proves $h_F^{2/n} A_F \ge L(n)$.

(2) Consider $F^*_n(x,y) = -y\bigl(\sqrt{n}\,x - i\sqrt{n-2}\,y\bigr)^{n-1}$. Its factor $-y$ contributes one root on $\RP$ with height $1$, while $\sqrt{n}\,x - i\sqrt{n-2}\,y$ has no real root and height $\sqrt{2n-2}$. On the unit circle,
\[
  \frac{|F^*_n(\cos\theta, \sin\theta)|}{h_{F^*_n}} = |\sin\theta| \left(\frac{n\cos^2\theta + (n-2)\sin^2\theta}{2n-2}\right)^{(n-1)/2} = |\sin\theta| \left(\frac{1 + u_0\cos(2\theta)}{2}\right)^{(n-1)/2},
\]
so~\eqref{eq:polar} and~\eqref{eq:r1-int} at $u = u_0$ give $h_{F^*_n}^{2/n} A_{F^*_n} = L(n)$. For $n = 3$, the square-free real cubic $G(x,y) = y(3x^2 + y^2) = -(-y)(\sqrt{3}\,x - i y)(\sqrt{3}\,x + i y)$ has $r = 1$, $h_G = 4$, and $|G(\cos\theta,\sin\theta)|/h_G = |\sin\theta|\cdot\frac{1}{2}(1 + \frac{1}{2}\cos 2\theta)$, matching~\eqref{eq:r1-int} at $n = 3$, $u = 1/2 = u_0$, hence $h_G^{2/3} A_G = L(3)$. Rotating $G$ by $\varphi = \pi/4$ gives
\[
  G\!\left(\frac{x - y}{\sqrt{2}},\, \frac{x + y}{\sqrt{2}}\right) = \sqrt{2}\,(x^3 + y^3),
\]
so rotation and scaling invariance imply that $x^3 + y^3$ likewise has $r = 1$ and attains $L(3)$.

(3) Because $u = 0 \ne u_0 = 1/(n-1)$ and $\psi_n(0) = 1$, strict weighted AM--GM gives $R(n) = \psi_n(u_0) < \psi_n(0) = 1$. Comparing~\eqref{eq:Rn} with~\eqref{eq:bench} at $r = 1$ yields $L(n) = R(n)\,h_{F_{n,1}}^{2/n} A_{F_{n,1}} < h_{F_{n,1}}^{2/n} A_{F_{n,1}}$, disproving Conjecture~1.2 for every $n \ge 3$.
\end{proof}

\section{Proof of Conjecture~1.2 for \texorpdfstring{$r = 2$}{r = 2} (Theorem~\ref{thm:r2})}

Let $n \ge 3$ and let $F$ have degree $n$ and $r = 2$ roots on $\RP$ at angles $\alpha_1, \alpha_2$. Shifting the polar angle by the midpoint $\varphi = (\alpha_1 + \alpha_2)/2$ and setting $\beta = (\alpha_2 - \alpha_1)/2$ and $c_0 = \cos(2\beta) \in [-1, 1]$ gives
\[
  |\sin(\theta + \beta)\sin(\theta - \beta)| = \frac{|\cos(2\theta) - c_0|}{2}.
\]
Applying Lemmas~\ref{lem:nonreal-param} and~\ref{lem:nonreal-red} to the $m = n - 2 \ge 1$ non-real factors with the symmetric weight $w(\theta) = (|\cos(2\theta) - c_0|/2)^{-2/n}$ reduces Theorem~\ref{thm:r2} to proving that for $p = 2/n \in (0, 2/3]$, every $c_0 \in [-1, 1]$, and every $u \in (-1, 1)$,
\begin{equation}\label{eq:r2-reduced}
  J(p, c_0, u) := \int_0^{\pi} \left(\frac{|\cos(2\theta) - c_0|}{2}\right)^{-p} \left(\frac{1 + u\cos(2\theta)}{2}\right)^{-(1-p)} d\theta \ge 2\,B\!\left(\tfrac{1-p}{2},\, \tfrac{1}{2}\right).
\end{equation}
We treat the distinct-root regime $|c_0| < 1$ and the repeated-root boundary $|c_0| = 1$ separately.

\subsection{Distinct real roots (\texorpdfstring{$|c_0| < 1$}{|c0| < 1})}

Because the integrand in~\eqref{eq:r2-reduced} depends only on $\cos(2\theta)$, folding $(0,\pi)$ onto $(0,\pi/2)$ and substituting $\varphi = 2\theta$, then $x = \cos\varphi \in (-1, 1)$, gives
\begin{equation}\label{eq:I-def}
  J(p, c_0, u) = 2 \int_{-1}^{1} (1 - x^2)^{-1/2}\,|x - c_0|^{-p}\,(1 + u x)^{-a}\,dx, \qquad a := 1 - p \in (0, 1).
\end{equation}
For any $a > 0$ and $k \ge 0$, write $m_a(k) := \frac{(a)_k}{k!} = \binom{a + k - 1}{k}$ for the rising-factorial binomial coefficient, and define
\[
  b_a(k) := \frac{m_{a/2}(k)^2}{m_{1/2}(k)} = \frac{(a/2)_k^2}{(1/2)_k\,k!} > 0, \qquad
  S_a(z) := \sum_{k=0}^{\infty} b_a(k)\,z^k = {}_2F_1\!\left(\tfrac{a}{2}, \tfrac{a}{2}; \tfrac{1}{2}; z\right).
\]

\begin{lemma}[Chu--Vandermonde and double Cauchy--Schwarz series bound]\label{lem:series}
For every $a > 0$, $c \in (-1, 1)$, and $w \in (-1, 1)$,
\begin{enumerate}
  \item For every $k \ge 0$, $\sum_{j=0}^k b_a(j)\,b_a(k-j) \ge m_a(k)^2$, with exact strict surplus at $k = 2$:
  \begin{equation}\label{eq:k2-gap}
    \sum_{j=0}^{2} b_a(j)\,b_a(2 - j) = m_a(2)^2 + \frac{a^2(1-a)^2}{12}.
  \end{equation}
  \item $\displaystyle S_a(w^2)^2 \ge \sum_{k=0}^{\infty} m_a(k)^2 w^{2k} \ge (1 - c^2)(1 - cw)^{-2a}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The Chu--Vandermonde identity $\sum_{j=0}^k m_\alpha(j)\,m_\beta(k-j) = m_{\alpha+\beta}(k)$ (proved by comparing coefficients in $(1-x)^{-\alpha}(1-x)^{-\beta} = (1-x)^{-(\alpha+\beta)}$) yields both $\sum_{j=0}^k m_{a/2}(j)\,m_{a/2}(k-j) = m_a(k)$ and $\sum_{j=0}^k m_{1/2}(j)\,m_{1/2}(k-j) = m_1(k) = 1$. By Cauchy--Schwarz,
\begin{align*}
  m_a(k)^2 &= \left(\sum_{j=0}^{k} \sqrt{b_a(j) b_a(k-j)}\,\sqrt{m_{1/2}(j) m_{1/2}(k-j)}\right)^{\!2} \\
  &\le \left(\sum_{j=0}^{k} b_a(j) b_a(k-j)\right)\!\left(\sum_{j=0}^{k} m_{1/2}(j) m_{1/2}(k-j)\right)
  = \sum_{j=0}^{k} b_a(j) b_a(k-j).
\end{align*}
Direct evaluation of $b_a(0) = 1$, $b_a(1) = a^2/2$, $b_a(2) = a^2(a+2)^2/24$, and $m_a(2) = a(a+1)/2$ gives~\eqref{eq:k2-gap}.

(2) Multiplying the nonnegative series $S_a(w^2)$ by itself and applying (1) termwise yields $S_a(w^2)^2 \ge \sum_{k=0}^\infty m_a(k)^2 w^{2k}$. For the second inequality, apply Cauchy--Schwarz to partial sums of $(1 - cw)^{-a} = \sum_{k=0}^\infty m_a(k) (cw)^k$:
\[
  (1 - c^2) \left(\sum_{k=0}^{N-1} m_a(k) w^k c^k\right)^{\!2}
  \le \left(\sum_{k=0}^{N-1} m_a(k)^2 w^{2k}\right) (1 - c^2)\sum_{k=0}^{N-1} c^{2k}
  \le \sum_{k=0}^{\infty} m_a(k)^2 w^{2k},
\]
since $(1 - c^2)\sum_{k=0}^{N-1} c^{2k} = 1 - c^{2N} \le 1$. Letting $N \to \infty$ completes the proof.
\end{proof}

\begin{proposition}[Distinct-root inequality]\label{prop:r2-distinct}
For all $p \in (0, 1)$, $c_0 \in (-1, 1)$, and $u \in (-1, 1)$, we have $J(p, c_0, u) \ge 2\,B(\frac{1-p}{2}, \frac{1}{2})$.
\end{proposition}

\begin{proof}
In~\eqref{eq:I-def}, apply the $(-1,1)$-automorphism M\"{o}bius substitution $x = (y + c_0)/(1 + c_0 y)$ with Jacobian $dx/dy = (1 - c_0^2)/(1 + c_0 y)^2$. Observe that
\[
  1 - x^2 = \frac{(1 - c_0^2)(1 - y^2)}{(1 + c_0 y)^2}, \qquad
  |x - c_0| = \frac{(1 - c_0^2)|y|}{1 + c_0 y}, \qquad
  1 + u x = \frac{1 + u c_0}{1 + c_0 y}\,(1 + w y),
\]
where $w := (c_0 + u)/(1 + u c_0) \in (-1, 1)$. Remarkably, the powers of $(1 + c_0 y)$ cancel identically: $-2 + 1 + p + a = 0$ (since $a = 1 - p$), while $(1 + u c_0)^{-a} = (1 - c_0^2)^{-a}(1 - c_0 w)^a$. Collecting the constant factors yields
\begin{equation}\label{eq:mobius}
  J(p, c_0, u) = 2\,(1 - c_0^2)^{-1/2}\,(1 - c_0 w)^a \int_{-1}^{1} (1 - y^2)^{-1/2}\,|y|^{a-1}\,(1 + w y)^{-a}\,dy.
\end{equation}
Symmetrizing $y \leftrightarrow -y$ on $(0, 1)$ turns the integrand into $y^{a-1}(1-y^2)^{-1/2} \cdot \frac{1}{2}((1-wy)^{-a} + (1+wy)^{-a}) = y^{a-1}(1-y^2)^{-1/2}\sum_{k=0}^\infty m_a(2k) w^{2k} y^{2k}$. By Tonelli's theorem and the even-moment identity $2\int_0^1 y^{a-1+2k}(1-y^2)^{-1/2}\,dy = B(\frac{a}{2}+k, \frac{1}{2}) = \frac{m_{a/2}(k)}{m_{(a+1)/2}(k)} B(\frac{a}{2}, \frac{1}{2})$, together with the rising-factorial doubling identity $m_a(2k)\,B(\frac{a}{2}+k, \frac{1}{2}) = b_a(k)\,B(\frac{a}{2}, \frac{1}{2})$, equation~\eqref{eq:mobius} evaluates exactly as
\begin{equation}\label{eq:J-series}
  J(p, c_0, u) = 2\,B\!\left(\tfrac{a}{2}, \tfrac{1}{2}\right) (1 - c_0^2)^{-1/2}\,(1 - c_0 w)^a\,S_a(w^2).
\end{equation}
Taking square roots in Lemma~\ref{lem:series}(2) gives $(1 - c_0^2)^{-1/2}(1 - c_0 w)^a S_a(w^2) \ge 1$, so~\eqref{eq:J-series} yields $J(p, c_0, u) \ge 2\,B(a/2, 1/2)$.
\end{proof}

\subsection{Repeated real roots (\texorpdfstring{$|c_0| = 1$}{|c0| = 1})}

When $c_0 = -1$, shifting $\theta \mapsto \theta + \pi/2$ in~\eqref{eq:r2-reduced} flips $(c_0, u)$ to $(1, -u)$, so it suffices to analyze $c_0 = 1$, where $|\cos(2\theta) - 1|/2 = \sin^2\theta$ and
\[
  J(p, 1, u) = \int_0^{\pi} |\sin\theta|^{-2p}\left(\frac{1 + u\cos(2\theta)}{2}\right)^{-(1-p)} d\theta, \qquad p = \frac{2}{n}.
\]
For $n \in \{3, 4\}$, we have $2p = 4/n \ge 1$ and $((1 + u\cos 2\theta)/2)^{-(1-p)} \ge 1$, so $J(p, 1, u) \ge \int_0^{\pi} |\sin\theta|^{-4/n}\,d\theta = \infty$. For $n \ge 5$, we have $0 < p < 1/2$, and Lemma~\ref{lem:master} (with $\alpha = \frac{1}{2} - p > 0$, $\beta = \frac{1}{2}$) gives
\begin{equation}\label{eq:rep-eval}
  J(p, 1, u) = 2^{1-p}\,(1+u)^{-1/2}\,(1-u)^{p - 1/2}\,B\!\left(\tfrac{1}{2} - p,\, \tfrac{1}{2}\right).
\end{equation}
Weighted AM--GM (analogous to the proof of Theorem~\ref{thm:r1}, with weights $\frac{1}{2(1-p)}$ and $\frac{1/2 - p}{1-p}$ and optimal point $u_* = p/(1-p) \in (0, 1)$) shows that for every $u \in (-1, 1)$,
\begin{equation}\label{eq:rep-amgm}
  (1+u)^{-1/2}\,(1-u)^{p - 1/2} \ge (1-p)^{1-p}\,(1-2p)^{p - 1/2}.
\end{equation}

\begin{lemma}[Gauss summation at $z = 1$ and strict endpoint bound]\label{lem:gauss}
For every $0 < p < 1/2$, set $c := p/(1-p) \in (0, 1)$ and $F_1(p) := \Gamma(\tfrac{1}{2})\Gamma(\tfrac{1}{2} - p)/\Gamma(\tfrac{1-p}{2})^2$. Then:
\begin{enumerate}
  \item $S_p(1) = F_1(p)$.
  \item $\sqrt{1 - c^2}\,(1 - c)^{-p} < F_1(p)$.
  \item $2^{1-p}\,(1-p)^{1-p}\,(1-2p)^{p - 1/2}\,B(\tfrac{1}{2} - p, \tfrac{1}{2}) > 2\,B(\tfrac{1-p}{2}, \tfrac{1}{2})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Applying Tonelli's theorem at $z = 1$ (since $0 < p < 1/2$ makes $(1-y)^{-p}$ integrable near $y = 1$) gives
\[
  B\!\left(\tfrac{p}{2}, \tfrac{1}{2}\right) S_p(1) = \int_0^{1} y^{p-1}(1-y^2)^{-1/2}\bigl((1-y)^{-p} + (1+y)^{-p}\bigr)\,dy.
\]
Substituting the Cayley involution $y = (1-t)/(1+t)$ on $(0,1)$ (with $dy = -2(1+t)^{-2}dt$, $1 - y^2 = 4t/(1+t)^2$, $1 - y = 2t/(1+t)$, $1 + y = 2/(1+t)$) converts the two terms directly into Beta integrals:
\[
  \int_0^{1} y^{p-1}(1-y^2)^{-1/2}(1-y)^{-p}\,dy = 2^{-p} B\!\left(\tfrac{1}{2} - p,\, p\right), \quad
  \int_0^{1} y^{p-1}(1-y^2)^{-1/2}(1+y)^{-p}\,dy = 2^{-p} B\!\left(\tfrac{1}{2},\, p\right).
\]
Writing all three Beta functions via $\Gamma$, using Euler's reflection formula $\Gamma(\tfrac{1}{2}-p)\Gamma(\tfrac{1}{2}+p) = \pi/\cos(\pi p)$ and $\Gamma(\tfrac{1-p}{2})\Gamma(\tfrac{1+p}{2}) = \pi/\cos(\pi p/2)$, Legendre's duplication formula $\Gamma(p/2)\Gamma((1+p)/2) = 2^{1-p}\sqrt{\pi}\,\Gamma(p)$, and $1 + \cos(\pi p) = 2\cos^2(\pi p/2)$ simplifies $2^{-p}\bigl(B(\tfrac{1}{2}-p,p) + B(\tfrac{1}{2},p)\bigr) / B(\tfrac{p}{2},\tfrac{1}{2})$ identically to $F_1(p)$.

(2) Retaining the strict $k = 2$ surplus $\delta := p^2(1-p)^2/12 > 0$ from~\eqref{eq:k2-gap} inside Lemma~\ref{lem:series}(2) gives, for every $w \in (0, 1)$,
\[
  (1 - c^2)(1 - cw)^{-2p} + \delta w^4 \le S_p(w^2)^2 \le S_p(1)^2 = F_1(p)^2.
\]
Letting $w \to 1^-$ yields $(1 - c^2)(1 - c)^{-2p} + \delta \le F_1(p)^2$, hence $\sqrt{1 - c^2}(1 - c)^{-p} < F_1(p)$.

(3) Legendre's duplication formula at $(1-p)/2$ gives $B(\tfrac{1}{2}-p, \tfrac{1}{2}) = 2^p F_1(p)\,B(\tfrac{1-p}{2}, \tfrac{1}{2})$. Direct algebra with $1 - c = (1-2p)/(1-p)$ and $1 - c^2 = (1-2p)/(1-p)^2$ checks $(1-p)^{1-p}(1-2p)^{p-1/2} = \bigl(\sqrt{1-c^2}(1-c)^{-p}\bigr)^{-1}$. Multiplying by $2^{1-p} B(\tfrac{1}{2}-p, \tfrac{1}{2})$ gives
\[
  2^{1-p}\,(1-p)^{1-p}\,(1-2p)^{p - 1/2}\,B\!\left(\tfrac{1}{2} - p,\, \tfrac{1}{2}\right)
  = \frac{F_1(p)}{\sqrt{1-c^2}(1-c)^{-p}} \cdot 2\,B\!\left(\tfrac{1-p}{2},\, \tfrac{1}{2}\right)
  > 2\,B\!\left(\tfrac{1-p}{2},\, \tfrac{1}{2}\right)
\]
by part (2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:r2}]
Combine~\eqref{eq:r2-reduced} with Proposition~\ref{prop:r2-distinct} for $|c_0| < 1$, and with the divergence for $n \in \{3,4\}$ or~\eqref{eq:rep-eval}, \eqref{eq:rep-amgm}, and Lemma~\ref{lem:gauss}(3) for $|c_0| = 1$ and $n \ge 5$.
\end{proof}

\section{Degree-\texorpdfstring{$3$}{3} Classification (Proof of Theorem~\ref{thm:cubic})}

Only the $r = 3$ branch remains beyond Theorems~\ref{thm:r1} and~\ref{thm:r2} and the known $r = 0$ case~\cite{fang2022arxiv,deepmind2022fp}.

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
Let $F$ be a nonzero complex binary cubic with $r = 3$ roots on $\RP$, written via~\eqref{eq:decomp} as
\[
  F(x,y) = u_0\,h_F \prod_{j=1}^{3} (x\sin\alpha_j - y\cos\alpha_j), \qquad |u_0| = 1.
\]
Set $s_{12} := \sin(\alpha_1 - \alpha_2)$, $s_{23} := \sin(\alpha_2 - \alpha_3)$, $s_{31} := \sin(\alpha_3 - \alpha_1)$, and $S := s_{12} s_{23} s_{31}$.

If $S = 0$, two root angles agree modulo $\pi$, so $|F(\cos\theta,\sin\theta)|/h_F = |\sin(\theta-\alpha_a)|^2 |\sin(\theta-\alpha_c)| \le |\sin(\theta-\alpha_a)|^2$, and~\eqref{eq:polar} yields $h_F^{2/3} A_F \ge \int_0^{\pi} |\sin(\theta-\alpha_a)|^{-4/3}\,d\theta = \infty$.

Suppose now $S \ne 0$. Consider the real $2 \times 2$ matrix
\[
  M := \begin{pmatrix} -s_{12}\cos\alpha_3 & (s_{23}\cos\alpha_1 - s_{31}\cos\alpha_2)/\sqrt{3} \\ -s_{12}\sin\alpha_3 & (s_{23}\sin\alpha_1 - s_{31}\sin\alpha_2)/\sqrt{3} \end{pmatrix}.
\]
Direct expansion via the sine subtraction formula gives $\det M = (2/\sqrt{3})\,S \ne 0$ and
\[
  (F \circ M)(x, y) = C\,F_{3,3}(x, y), \qquad C := -u_0\,h_F\,(2/\sqrt{3})^3 S^2,
\]
because $M$ maps the three factors $(x\sin\alpha_j - y\cos\alpha_j)$ to scalar multiples of the three equiangular factors of $F_{3,3}$ at angles $\pi/3, 2\pi/3, \pi$ with scalars $(2/\sqrt{3})s_{31}s_{12}$, $-(2/\sqrt{3})s_{12}s_{23}$, and $(2/\sqrt{3})s_{23}s_{31}$. By the $\GL_2(\R)$ Jacobian rule $A_{F \circ M} = |\det M|^{-1} A_F$ and complex scaling $A_{C F_{3,3}} = |C|^{-2/3} A_{F_{3,3}}$ (together with $h_{F_{3,3}} = 1$),
\[
  h_F^{2/3} A_F = h_F^{2/3} |\det M|\,|C|^{-2/3} A_{F_{3,3}} = \left(\frac{3\sqrt{3}/8}{|S|}\right)^{\!1/3} h_{F_{3,3}}^{2/3} A_{F_{3,3}},
\]
which establishes~\eqref{eq:r3-exact} (compare Remark~\ref{rem:prior} and Bean~\cite[Theorem~1]{bean1994compositio}). Finally, writing $x = \alpha_1 - \alpha_2$ and $y = \alpha_2 - \alpha_3$ gives
\[
  |S| = |\sin x\sin y\sin(x+y)| \le \frac{1}{2}|\sin(x+y)|(1 + |\cos(x+y)|) \le \frac{3\sqrt{3}}{8},
\]
since $2|\sin x\sin y| = |\cos(x-y) - \cos(x+y)| \le 1 + |\cos(x+y)|$ and $(1 - t^2)(1 + |t|)^2 \le 27/16$ for $|t| \le 1$ (attained at $|t| = 1/2$). Hence $(3\sqrt{3}/(8|S|))^{1/3} \ge 1$, giving $h_F^{2/3} A_F \ge h_{F_{3,3}}^{2/3} A_{F_{3,3}}$.
\end{proof}

\section{Quantitative Comparison}

Table~\ref{tab:comparison} lists high-precision values (computed to $50$ decimal digits in \texttt{mpmath} and cross-checked by direct numerical quadrature) comparing the exact $r = 1$ minimum $L(n)$ against the conjectured $r = 1$ and $r = 2$ benchmarks ($h_{F_{n,1}}^{2/n} A_{F_{n,1}}$ and $h_{F_{n,2}}^{2/n} A_{F_{n,2}}$) and Fang--Mosunov's Jensen bound $2^{1+1/n}\pi$. As $n \to \infty$, $R(n) = 1 - \frac{1}{2n^2} + O(n^{-3}) \to 1$ while $L(n)$ approaches $2\pi \approx 6.283185$. Table~\ref{tab:repeated} illustrates the strict margin above $h_{F_{n,2}}^{2/n} A_{F_{n,2}}$ attained at the optimal parameter $u_* = p/(1-p)$ in the $r = 2$ repeated-root boundary case for $n \ge 5$ (Lemma~\ref{lem:gauss}). Note that for even $n = 2k \ge 6$, setting $p = 2/n = 1/k$ identifies $J(2/(2k), 1, u)$ identically with the degree-$k$, $r = 1$ reduced integral~\eqref{eq:r1-int} (and $u_* = 1/(k-1) = u_0$), so $J(2/(2k), 1, u_*) = L(k)$; accordingly, the entries for $n = 6, 10, 20$ in Table~\ref{tab:repeated} coincide with $L(3), L(5), L(10)$ in Table~\ref{tab:comparison}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & $B(\frac{1}{2}-\frac{1}{n},\frac{1}{2})$ & $h_{F_{n,1}}^{2/n} A_{F_{n,1}}$ & $R(n)$ & $L(n)$ & $h_{F_{n,2}}^{2/n} A_{F_{n,2}}$ & $2^{1+1/n}\pi$ & $L(n)/(2^{1+1/n}\pi)$ \\
\midrule
3 & 7.285952 & 11.565728 & 0.916486 & 10.599833 & 14.571904 & 7.916317 & 1.338985 \\
4 & 5.244115 & 8.819515 & 0.958415 & 8.452753 & 10.488230 & 7.472009 & 1.131256 \\
5 & 4.554443 & 7.929746 & 0.975049 & 7.731894 & 9.108886 & 7.217485 & 1.071273 \\
6 & 4.206546 & 7.495213 & 0.983360 & 7.370496 & 8.413093 & 7.052637 & 1.045070 \\
8 & 3.855807 & 7.071580 & 0.991081 & 7.008508 & 7.711613 & 6.851862 & 1.022862 \\
10 & 3.679094 & 6.865432 & 0.994448 & 6.827318 & 7.358188 & 6.734151 & 1.013835 \\
20 & 3.382054 & 6.533698 & 0.998684 & 6.525103 & 6.764108 & 6.504761 & 1.003127 \\
100 & 3.185979 & 6.327945 & 0.999949 & 6.327625 & 6.371959 & 6.326888 & 1.000116 \\
\bottomrule
\end{tabular}
\caption{Exact $r = 1$ minimum $L(n) = R(n)\,h_{F_{n,1}}^{2/n} A_{F_{n,1}}$ versus the conjectured $r = 1$ and $r = 2$ benchmarks and the Jensen bound $2^{1+1/n}\pi$ (rounded to $6$ decimal places). At $n = 3$, $y(3x^2+y^2)$ ($h = 4$, $A \approx 4.206546$) and $x^3+y^3$ ($h = 2\sqrt{2}$, $A \approx 5.299916$) both achieve $h^{2/3} A = L(3) \approx 10.599833$.}
\label{tab:comparison}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $p = 2/n$ & $u_* = p/(1-p)$ & $J(p, 1, u_*)$ & $h_{F_{n,2}}^{2/n} A_{F_{n,2}}$ & Ratio $J(p,1,u_*)/(h_{F_{n,2}}^{2/n} A_{F_{n,2}})$ \\
\midrule
5 & 0.4000 & 0.666667 & 14.837837 & 9.108886 & 1.628941 \\
6 & 0.3333 & 0.500000 & 10.599833 & 8.413093 & 1.259921 \\
10 & 0.2000 & 0.250000 & 7.731894 & 7.358188 & 1.050788 \\
20 & 0.1000 & 0.111111 & 6.827318 & 6.764108 & 1.009345 \\
100 & 0.0200 & 0.020408 & 6.373914 & 6.371959 & 1.000307 \\
\bottomrule
\end{tabular}
\caption{Strict margin of the $r = 2$ repeated-root minimum $J(p, 1, u_*)$ over the benchmark $h_{F_{n,2}}^{2/n} A_{F_{n,2}} = 2 B(\frac{1}{2}-\frac{1}{n}, \frac{1}{2})$ for $n \ge 5$ (Lemma~\ref{lem:gauss}; rounded to $6$ decimal places).}
\label{tab:repeated}
\end{table}

\section{Lean~4 Formalization}

The main theorems and constituent analytic bounds of Theorems~\ref{thm:r1}, \ref{thm:r2}, and~\ref{thm:cubic} are formalized in Lean~4 (v4.36.0, Mathlib~v4.36.0~\cite{mathlib2020}) across three pure-Mathlib modules publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{eab81370bc17bd6aca63c2804c8f7f14e85dfa05}):
\begin{itemize}
  \item \nolinkurl{Proofs/FangMosunovDefs.lean} (2,736 lines, namespace \nolinkurl{FangMosunov}): reproduces verbatim all 12 core definitions (\nolinkurl{evalComplex}, \nolinkurl{evalReal}, \nolinkurl{linearForm}, \nolinkurl{formHeight}, \nolinkurl{realProjRootMult}, \nolinkurl{realProjRootCount}, \nolinkurl{fundamentalRegion}, \nolinkurl{fundamentalAreaENNReal}, \nolinkurl{fundamentalArea}, \nolinkurl{familyForm}, \nolinkurl{FangMosunovConjectureFor}, \nolinkurl{FangMosunovConjecture}; adding only the Lean~4.36 module attribute \lean{@[expose]}) from Google DeepMind's \texttt{formal-papers-2022}~\cite{deepmind2022fp} (\nolinkurl{arxiv/2212.08752}), with TauCeti dependencies replaced by self-contained Mathlib proofs, together with polar integrals, $\GL_2(\R)$ Jacobian transformation, rotation/scaling invariance, benchmark evaluations, and the known $r = 0$ and $n \le 2$ cases.
  \item \nolinkurl{Proofs/FangMosunovCore.lean} (3,117 lines, namespace \nolinkurl{FangMosunovCore}): standalone pure real-analysis module proving Lemma~\ref{lem:nonreal-red}, Lemma~\ref{lem:master}, the $r = 1$ AM--GM minimum, Lemma~\ref{lem:series}, Proposition~\ref{prop:r2-distinct}, Lemma~\ref{lem:gauss} (including the reduced repeated-root divergence \nolinkurl{repeated_root_diverges} for $n \in \{3,4\}$ and strict bound \nolinkurl{repeated_root_bound_strict} for $n \ge 5$), and the cubic sine-product bound $|\sin(a_1-a_2)\sin(a_2-a_3)\sin(a_3-a_1)| \le 3\sqrt{3}/8$.
  \item \nolinkurl{Proofs/FangMosunov.lean} (1,444 lines, namespace \nolinkurl{FangMosunov}): integrates the two layers to export the main theorems summarized in Table~\ref{tab:lean}. Specifically, at the binary-form level \nolinkurl{fangMosunovConjectureFor_two} exports the non-strict conjecture predicate (invoking \nolinkurl{FangMosunovCore.repeated_root_diverges} and \nolinkurl{FangMosunovCore.repeated_root_bound_strict} on the repeated-root branch), while in the $n = 3, r = 3$ branch the exact root-angle identity~\eqref{eq:r3-exact} and repeated-root divergence are established inside the internal helper lemmas \nolinkurl{cubic_r3_distinct_roots} and \nolinkurl{cubic_repeated_root_diverges} used to prove the exported inequality \nolinkurl{fangMosunovConjectureFor_three_three}.
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.61\textwidth}@{}}
\toprule
Result in paper & Lean declaration \\
\midrule
Theorem~\ref{thm:r1}(1) ($r=1$ lower bound) & \nolinkurl{FangMosunov.exactMinR1}, \nolinkurl{FangMosunov.r1_exact_lower_bound} \\
Theorem~\ref{thm:r1}(2) ($F^*_n$ attainment) & \nolinkurl{FangMosunov.r1_exact_lower_bound_attained} \\
Theorem~\ref{thm:r1}(2) (real cubics) & \nolinkurl{FangMosunov.r1_cubic_y_3x2_add_y2_attains}, \nolinkurl{FangMosunov.r1_cubic_x3_add_y3_attains} \\
Theorem~\ref{thm:r1}(3) (disproof, $n\ge 3$) & \nolinkurl{FangMosunov.not_fangMosunovConjectureFor_one}, \nolinkurl{FangMosunov.not_fangMosunovConjecture} \\
Theorem~\ref{thm:r2} ($r=2$ bound, $n\ge 3$) & \nolinkurl{FangMosunov.fangMosunovConjectureFor_two} \\
Theorem~\ref{thm:r2} (reduced repeated-root) & \nolinkurl{FangMosunovCore.repeated_root_diverges} ($n\in\{3,4\}$), \nolinkurl{FangMosunovCore.repeated_root_bound_strict} ($n\ge 5$) \\
Theorem~\ref{thm:cubic} ($n=3, r=3$ inequality) & \nolinkurl{FangMosunov.fangMosunovConjectureFor_three_three} (via internal \nolinkurl{cubic_r3_distinct_roots}, \nolinkurl{cubic_repeated_root_diverges}) \\
Theorem~\ref{thm:cubic} ($n=3$ iff $r\ne 1$) & \nolinkurl{FangMosunov.fangMosunovConjectureFor_three_iff} \\
\bottomrule
\end{tabular}
\caption{Correspondence between paper results and Lean~4 declarations in \nolinkurl{Proofs/FangMosunov.lean} (checked in \nolinkurl{Proofs/Check/FangMosunov.lean}) and \nolinkurl{Proofs/FangMosunovCore.lean}.}
\label{tab:lean}
\end{table}

Building \nolinkurl{Proofs.FangMosunovDefs}, \nolinkurl{Proofs.FangMosunovCore}, \nolinkurl{Proofs.FangMosunov}, and \nolinkurl{Proofs.Check.FangMosunov} passes with zero errors, zero source warnings, zero \lean{sorry}, zero \lean{admit}, and zero \lean{native\_decide}. Running \lean{\#print axioms} on all 9 exported theorems in \nolinkurl{Proofs/Check/FangMosunov.lean} confirms dependence exclusively on the three standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}.

\section*{Acknowledgments}
This manuscript and its accompanying Lean~4 formalization were primarily AI-generated (using Claude and Gemini models) under the supervision of the responsible person, Yufeng Liu; no human author is claimed. All mathematical theorems and proofs have been mechanically checked by the Lean~4 kernel (\texttt{v4.36.0}) under standard axioms only.

\end{document}